\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=26mm,bottom=26mm,headheight=15pt,headsep=8mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathpazo,microtype,booktabs,enumitem,tikz,fancyhdr}
\usetikzlibrary{calc,positioning}
\usepackage[hidelinks]{hyperref}
\definecolor{sea}{HTML}{106560}
\definecolor{ink}{HTML}{193950}
\definecolor{rust}{HTML}{9C4225}

\title{A relaxation of Nešetřil's Pentagon Problem}
\author{
Jan Volec\thanks{Department of Theoretical Computer Science, Faculty of Information Technology, Czech Technical University in Prague, Th\'akurova 9, Prague, 160 00, Czech Republic. E-mail: {\tt jan@ucw.cz}
Research of this author was supported by the grant 23-06815M of the Grant Agency of the Czech Republic.
}}
\date{\today}

\newtheorem{thm}{Theorem}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\theoremstyle{definition}
\newtheorem{question}[thm]{Question}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\ch}{\chi_{\mathrm c}}
\newcommand{\girth}{\operatorname{girth}}
\newcommand{\om}{\omega}
\newcommand{\ind}[1]{\one_{\{#1\}}}
\newcommand{\mate}[1]{\overline{#1}}
\newcommand{\cost}{\mathcal C}
\newcommand{\tax}{\mathcal T}
\newcommand{\Hi}{\mathsf H}
\newcommand{\Lo}{\mathsf L}
\newcommand{\Up}{\mathsf T}
\newcommand{\oa}{R_{\mathrm o}}
\newcommand{\nb}{R_{\mathrm b}}
\newcommand{\nf}{R_{\mathrm f}}
\newcommand{\ed}{E_{\mathrm d}}
\newcommand{\et}{E_{\mathrm t}}
\newcommand{\low}{\ell}
\newcommand{\prior}{\pi}
\newcommand{\extra}{\eta}
\newcommand{\unit}{\mu}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\textsf{\small doi}\,\nolinkurl{#1}}}
\newcommand{\code}[1]{\texttt{\small #1}}
\newcommand{\secref}[1]{Section~\ref{#1}}
\newcommand{\sr}[1]{\S\ref{#1}}

\begin{document}
\maketitle

\begin{abstract}
We prove that every cubic graph of sufficiently large girth admits a circular
$(258,89)$-colouring. In particular its circular chromatic number is at most
$258/89<2.9$. This answers Question~3.3 of Hatami affirmatively, with a uniform
gap below three. The same bound holds for subcubic graphs.
We orient the edges missed by a maximum cut by comparing random ranks.
The ranks are shared along short paths and vary by at most one across certain
other edges. A separation argument allows a rank to be averaged while the
rest of a walk is held fixed. We bound the resulting sum over walks by
controlling four successive partial sums of vertex-dependent functions.
The proof of the cubic theorem, including the integer inequalities used in
this estimate, has been formalised in Lean.
\end{abstract}

\section{Introduction}\label{intro}

Write $G\to H$ if there is a homomorphism from $G$ to $H$. All graphs here
are finite and simple. For integers $p\ge 2q>0$ the circular clique $K_{p/q}$
has vertex set $\Z/p\Z$, with $a$ adjacent to $b$ if the least nonnegative
residue of $b-a$ lies in $[q,p-q]$. A circular $(p,q)$-colouring of $G$ is
a homomorphism $G\to K_{p/q}$. The circular chromatic number $\ch(G)$ is
the infimum of the ratios $p/q$ of such colourings. For graphs with an
edge the infimum is attained and $\chi(G)=\lceil\ch(G)\rceil$.
The cliques are ordered by their ratios. For $p/q\le p'/q'$ the map
$x\mapsto\lfloor p'x/p\rfloor\bmod p'$ takes $K_{p/q}$ to $K_{p'/q'}$,
as each directed arc of length at least $q$ scales to length at least $q'$
before rounding.
We refer to Vince~\cite{Vince} and Zhu~\cite{Zhu} for the background.

Brooks' theorem~\cite{Brooks} gives a homomorphism to $C_3$ for every cubic
graph of girth at least four. Nešetřil~\cite[Problem~9]{Nes99} asked whether
one can replace $C_3$ by $C_5$ by taking the girth sufficiently large.
Since $K_{5/2}$ is a pentagon, this amounts to asking for $\ch(G)\le 5/2$.
Hatami~\cite[Question~3.3]{Hatami} proposed the following first step.

\begin{question}[Hatami]\label{qhat}
Does every cubic graph $G$ of sufficiently large girth satisfy $\ch(G)<3$?
\end{question}

The size of the saving in Question~\ref{qhat} could a priori depend on $G$.
Zhu~\cite[\S10, following Question~10.1]{Zhu} asks explicitly for a common
upper bound strictly smaller than three. We prove the following.

\begin{thm}\label{main}
There is an integer $g_0$ such that every cubic graph $G$ of girth at least
$g_0$ has a map $f\colon V(G)\to\Z/258\Z$ satisfying
\[
  89\ \le\ (f(y)-f(x))\bmod 258\ \le\ 169
  \qquad\text{for every }xy\in E(G).
\]
In particular, $\ch(G)\le 258/89$.
\end{thm}

Theorem~\ref{main} answers Hatami's Question~3.3 affirmatively.
The original Pentagon Problem asks for the stronger bound $\ch(G)\le 5/2$.
Theorem~\ref{main}
requires neither connectivity nor the absence of bridges. An explicit threshold
appears in~\eqref{eq:threshold}. We obtain the following form
as well, in the setting of Nešetřil~\cite[\S7.5, Conjecture~7.3]{Nes13}.

\begin{cor}\label{subc}
Every graph of maximum degree at most three and girth at least $g_0$ admits
a circular $(258,89)$-colouring.
\end{cor}

\subsection{The choice of target}

For a fixed odd cycle longer than the pentagon the corresponding problem has a
negative answer. Kostochka, Nešetřil and Smolíková~\cite{KNS} excluded $C_{11}$
as a universal target, and Wanless and Wormald~\cite{WW} excluded $C_9$.
Hatami~\cite[Theorem~2.2]{Hatami} proved that a random cubic graph
asymptotically almost surely has no homomorphism to $C_7$. Since $C_7=K_{7/3}$
up to isomorphism, his Corollary~3.1 gives cubic graphs of arbitrarily large
girth with $\ch(G)>7/3$. In the notation of his Question~3.2 put
\[
 r^*=\inf_{g\ge 4}\ \sup\{\ch(G): G\text{ cubic},\ \girth(G)\ge g\}.
\]
Thus Hatami's result and Theorem~\ref{main} give
\begin{equation}\label{eq:interval}
             \frac{7}{3}\ \le\ r^*\ \le\ \frac{258}{89}.
\end{equation}
The strict inequality for the individual examples need not be strict after
taking the infimum. Similarly, a bound $r^*\le 5/2$ alone would leave an
endpoint issue for the pentagon conjecture.

Several developments following Hatami's paper clarify the role of the
target. Hajiabolhassan~\cite{Haj} reformulated the pentagon problem as
ordinary three-colourability of an auxiliary graph. Replace each edge by a
path of length three and join vertices linked by a walk of length exactly
five in the subdivision. For graphs of sufficiently large girth,
three-colourability of this graph is equivalent to a homomorphism of the
original graph to $C_5$. For example, the endpoints of
a path of length two in a tree are at distance at most five but admit no
walk of length five between them.

A second direction uses cuts. Deleting any one edge of $C_5$ leaves a path,
so the other four edges form a cut. Pulling back these five cuts shows that
a homomorphism to $C_5$ partitions the edge set into five complements of
cuts. DeVos and Šámal~\cite[Theorem~1.3]{DS} proved that every subcubic
graph of girth at least $17$ admits five disjoint cut complements, or
equivalently, a homomorphism to the Clebsch graph. In their discussion
following Conjecture~1.6 they single out the problem of narrowing the
interval $[7/3,3]$ for $r^*$.

A third direction restricts the class of source graphs. Nešetřil and
Ossona de Mendez~\cite{NO} obtained the much stronger bound $2+\varepsilon$
at large girth for each class with subexponential expansion. Hatami's
examples explain why such a conclusion cannot extend to all cubic graphs.

For random graphs, Frieze and Pegden~\cite[Theorem~3]{FP} adapted Hatami's
counting argument to prove that $G(n,4/n)$ asymptotically almost surely
does not map to $C_5$. For random \emph{cubic} graphs Schmidt, Guenther and
Zdeborová~\cite{SGZ} found evidence in favour of a $C_5$-colouring by the
cavity method and simulated annealing. Theorem~\ref{main} concerns every cubic
graph above a fixed girth threshold.

Finally, a circular $(p,q)$-colouring gives $p$ independent sets, obtained
by taking the preimages of all cyclic intervals of $q$ colours. Each vertex
belongs to exactly $q$ sets. Hence $\chi_{\mathrm f}\le\ch$, where
$\chi_{\mathrm f}$ denotes the fractional chromatic number. For cubic
graphs of large girth the fractional bounds include $8/3+o(1)$ of Hatami
and Zhu~\cite{HZ} and $2.2978$ of Kardoš, Král' and Volec~\cite{KKV}.
A recent preprint of Csóka and Gerencsér~\cite{CG} gives
$\chi_{\mathrm f}<49/22$. In a circular colouring the sets containing
each vertex must occur consecutively in a common cyclic order. This extra
condition is substantial, as is already clear from~\eqref{eq:interval}.

\subsection{Idea of the proof}

A maximum cut gives a two-colouring with a matching $M$ of monochromatic
edges. Think of the two colours as antipodes of a circle. To separate the
ends of an edge of $M$ we must decide in which direction to move them apart.
We express this choice by orienting $M$. A system of difference inequalities
then gives the desired colouring provided every closed walk satisfies
\[
                 178a\ \le\ 338b+80c,
\]
where $a,b$ count the forward and backward traversals of $M$ and $c$ counts
the edges of the cut. In particular, even a walk that uses two cut edges
between successive forward traversals gains $178-2\cdot80=18$ at each step
of this pattern.

We deal separately with the two shortest gaps. Across a gap of one cut edge
we arrange that successive matching traversals have opposite signs. Across
a gap of two cut edges we make successive signs behave like comparisons of
successive random numbers. A string of $t$ increases among $t+1$ independent
continuous ranks has probability $1/(t+1)!$. To retain part of this saving
we need to remember the rank where one comparison ends and the next begins.
For example, conditional on a last rank $b\in[0,1]$, the probability of two
successive increases is $\int_0^b a\,da=b^2/2$. Bounding the first comparison
by one would give only $b$.

There are two difficulties. Exact agreement of the ranks at a gap can
propagate arbitrarily far. We construct ranks from local random inputs,
allowing an error of one, and prove that certain comparisons can still be
averaged with the entire rest of the walk fixed. Moreover, the number of
possible continuations depends on the cut. We choose a second extremal
property of the cut and use switches on two, four and six vertices to
restrict these continuations. We then bound repeated partial sums of the
functions of the rank \emph{before} maximising over local configurations.
This keeps the same configuration through several successive comparisons.

The proof is organised around a weighted walk estimate. We first deduce
Theorem~\ref{main} from that estimate, then construct the ranks and prove
the estimate. The finite arithmetic is specified in
Appendix~\ref{app:num}. Appendices~\ref{app:lean} and~\ref{app:verify}
describe the formal theorem and how to verify its Lean certificate.

\section{From weighted walks to circular colourings}\label{reduction}

Fix a cut, given by $s\colon V(G)\to\{0,1\}$, and orient the edges $M$
outside the cut. For each ordered edge define
\[
 \om(x,y)=
 \begin{cases}
  178 & xy\in M\text{ traversed forwards},\\
  -338 & xy\in M\text{ traversed backwards},\\
  -80 & s(x)\ne s(y).
 \end{cases}
\]
These numbers come from doubling the colour scale. The required distances
are between $178$ and $338$ modulo $516$, so an antipodal difference of
$258$ can tolerate an error of $80$ in either direction.

There is also a direct connection with the orientation characterisation
of Goddyn, Tarsi and Zhang~\cite[Corollary~3.2]{GTZ}, see also
Zhu~\cite{Zhu02}. Orient every crossing from side zero to side one. On
a cycle $C$ with $a,b,c$ as in \secref{intro}, exactly half the crossings
go each way. Thus $|C^+|=a+c/2$ and $|C^-|=b+c/2$, where the signs refer
to agreement with a chosen traversal. The weight of the traversal is
\[
  178a-338b-80c
     =2\big(89|C|-258|C^-|\big).
\]
Nonpositivity in both directions is precisely the cycle condition
$258\min\{|C^+|,|C^-|\}\ge89|C|$. It is convenient to give the short
potential argument for the implication we need.

\begin{lem}\label{pot}
If every closed walk has nonpositive total weight, then $G\to K_{258/89}$.
\end{lem}
\begin{proof}
Let $h(x)$ be the largest weight of a walk ending at $x$, allowing arbitrary
starts and the empty walk. Deleting a closed subwalk can only increase the
weight, so this maximum exists. Appending a step gives
$h(y)-h(x)\ge\om(x,y)$. Applying the inequality in both directions bounds
$h(y)-h(x)$ between $178$ and $338$ on a forward edge of $M$ and between
$-80$ and $80$ on a crossing edge. Put $b(x)=h(x)+258s(x)$. On every
ordered edge there is an integer $j$ with
$178\le b(y)-b(x)+516j\le338$. The endpoints of this interval are even,
so
\[
  89\le \lfloor b(y)/2\rfloor-\lfloor b(x)/2\rfloor+258j\le169.
\]
Reducing $\lfloor b(x)/2\rfloor$ modulo $258$ gives the assertion.
\end{proof}

We use the following form of the local lemma of Erdős and Lovász~\cite{EL}.
\begin{lem}\label{lll}
Let finitely many events depend on subsets of a finite family of independent
variables. For each event suppose that the sum of the probabilities of
the event itself and all other events sharing a variable with it is at
most $1/4$. Then with positive probability no event occurs.
\end{lem}
\begin{proof}
For events $A_i$ put $x_i=2\Prob(A_i)$. For any set $S$ omitting $i$ we
have $\Prob(A_i\mid\bigcap_{j\in S}\overline A_j)\le x_i$.
Indeed, induct on $|S|$, first conditioning on avoidance of the events of
$S$ disjoint in variables from $A_i$. This leaves its probability unchanged.
Conditioning further on avoidance of the remaining events $T\subseteq S$
increases the upper bound by a factor at most
$\prod_{j\in T}(1-x_j)^{-1}\le(1-\sum_{j\in T}x_j)^{-1}\le 2$,
by the induction hypothesis applied successively. These products also
give positivity of every conditioning event by induction. Multiplying
the conditional avoidance probabilities finishes the proof.
\end{proof}

\subsection{The walk estimate}

We record all length parameters at once. The only purpose of their size
is to guarantee separation and make a small exponential saving effective.
Put $D=2^{40}$, $c_0=10^{23}$, and set
\begin{equation}\label{eq:threshold}
\begin{aligned}
 L&=2\,621\,440\,000\,000, & q_0&=2(L+6),\\
 k&=16\cdot4^{q_0}, & R&=9k(1+3\,072\,000),\\
 m&=10+L+4(10^8+1)^2\,4^{2R}c_0^2, & n&=10^8m,\\
 g_0&=6k+8+n+2R .
\end{aligned}
\end{equation}
We will declare some crossing edges \emph{deleted}. Deletion only affects
the random construction and the following multiplier. All edges remain
available to walks. Give a directed step $xy$ the factor
\begin{equation}\label{eq:rate}
 \lambda(x,y)=
 \begin{cases}
 3670 &\text{forward in }M,\\
 200\,000/D &\text{backward in }M,\\
 \lfloor D/40\rfloor/D &\text{undeleted crossing},\\
 1/D &\text{deleted crossing}.
 \end{cases}
\end{equation}
Write $\lambda(W)$ for the product over a walk $W$. Nonbacktracking means
that a step is never immediately reversed. Walks are ordered throughout.

\begin{prop}[Walk estimate]\label{walk}
Suppose $G$ is cubic and $\girth(G)\ge g_0$. There is a cut with a matching
$M$ of uncut edges, a set of deleted crossings and a random orientation of
$M$ with the following properties.
\begin{enumerate}
\item Every simple path of length $n$ traverses at most
$8192(\lfloor n/L\rfloor+1)$ deleted edges.
\item The random inputs are independent letters at the vertices. The
product on a walk depends only on letters within distance $R$ of its vertices.
\item For every vertex $z$,
\begin{equation}\label{eq:walk}
 \E\sum_{\substack{W\text{ nonbacktracking},\ |W|=n\\ z\in W}}\lambda(W)
                   \ \le\ (n+1)c_0^2 .
\end{equation}
\end{enumerate}
\end{prop}

The factors in~\eqref{eq:rate} have two tasks. They make positive weight
expensive, as we now show. At the same time the factor close to $1/40$ on
a crossing will offset the branching in the sum~\eqref{eq:walk}. The latter
task occupies most of the proof.

\begin{proof}[Proof of Theorem~\ref{main} assuming Proposition~\ref{walk}]
An event is bad if a given nonbacktracking walk $W$ of length $n$ satisfies
$\lambda(W)\ge 2^m$. By~\eqref{eq:walk} the sum of the probabilities for
walks through $z$ is at most $(n+1)c_0^2/2^m$. If two events share a
variable, their walks come within distance $2R$. Balls of radius $d$ have
at most $4^d$ vertices, by induction. Thus the sum in Lemma~\ref{lll} is
at most
\[
      (n+1)^2 4^{2R}c_0^2/2^m\ \le\ 1/4.
\]
Indeed $n+1\le(10^8+1)m$ and $2^m\ge m^3$ for $m\ge10$. Fix an outcome
avoiding all bad events.

For each step other than a deleted crossing we have
\begin{equation}\label{eq:ratecheck}
        (D\lambda(x,y))^{12251}\ \ge\ 2^{490041+815\om(x,y)}.
\end{equation}
This is an integer comparison. In the first three rows of~\eqref{eq:rate}
the bases on the left are $3670D$, $200\,000$, $27\,487\,790\,694$ and
the exponents on the right are $635111$, $214571$, $424841$, respectively.
For a deleted crossing we may subtract $700000$ from the exponent on the
right. Since $490041=40\cdot12251+1$, multiplication along a simple path
$W$ of length $n$ and positive weight yields
\[
 12251\log_2\lambda(W)
   \ \ge\ n-700000\cdot8192(\lfloor n/L\rfloor+1)
   \ >\ 12251m.
\]
The last inequality uses $n\ge L$ and
$12251/10^8+2\cdot700000\cdot8192/L<1$. Such a path would be bad.

If a positive closed walk exists, a shortest one is a simple cycle. Indeed
an internal repetition splits the walk, and traversing one edge out and
back gives negative weight. Start the cycle at the last minimum of its
partial sums. Every nonempty prefix now has positive weight, also after
wrapping past the old starting point since the total is positive. Its
first $n$ steps form a simple path by the girth assumption, a contradiction.
Lemma~\ref{pot} applies.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{subc}]
We include a completion argument, cf.~\cite[\S2]{DS}. Give each vertex $v$
of a subcubic graph $G$ exactly $3-\deg(v)$ distinct labels, with all labels
different across vertices. There is a finite group with one involutory
generator for each label and no nonempty reduced relation of length at most
$g_0$. To see this, take the set of words of length at most $g_0$ with no
equal consecutive letters, including the empty word. For a letter $a$,
pair each word $w$ with $wa$ whenever both belong to the set, fixing the
unpaired words. These permutations are involutions. In the group they
generate, a nonempty reduced word of length at most $g_0$ moves the empty
word, using the right action.

Take one copy of $G$ per group element $h$. For each label $a$ at $v$,
join $(v,h)$ to $(v,ha)$, counting each undirected edge once. The result
is simple and cubic. A short cycle using new edges would give a nonempty
relation by recording their labels. Consecutive equal labels would require
an immediate reversal or a return to the same vertex in one copy before
leaving it. Both are impossible on a simple cycle. Thus girth at least
$g_0$ is preserved. Apply Theorem~\ref{main} and restrict to one copy.
\end{proof}

\section{Choosing the cut}\label{struct}

From now on $G$ is as in Proposition~\ref{walk}. Take a maximum cut $s$.
Switching a vertex means changing its side. A vertex incident with two
uncut edges would improve the cut on switching, so the uncut edges form a
matching $M$. Write
\[
 X=V(M),\qquad U=V(G)\setminus X,\qquad
 N=\{xy\in E(G):x,y\in X,\ s(x)\ne s(y)\}.
\]
Among maximum cuts choose one maximising $|N|$. All definitions refer to
this cut unless a switch is explicitly made. Write $\mate x$ for the
mate of $x\in X$ in $M$.

\subsection{A surplus inequality}

A tree $T$ of crossing edges on fewer than $g_0$ vertices is induced in
$G$, since a chord would give a short cycle. Exactly $|V(T)|+2$ edges
leave $T$, of which $|V(T)\cap X|$ belong to $M$. Switching all its vertices
changes the cut size by $\sigma(T)-2$, where
\begin{equation}\label{eq:surplus}
       \sigma(T)=|V(T)\cap X|-|V(T)\cap U|\ \le\ 2.
\end{equation}
We call $\sigma(T)$ the surplus. In particular $N$ is a matching, since
a two-edge path in $N$ would have surplus three.

Call the ends of $N$ \emph{marked}. A vertex $x\in X$ is \emph{tagged} if
$\mate x$ is marked. These are different conditions. Vertices of $U$ with
one, two or three neighbours in $X$ will be called \emph{singles},
\emph{doubles} and \emph{claw centres}, respectively. A \emph{contact} at
$x\in X$ is a path $xuy$ with $u\in U$ and $y\in X\setminus\{x\}$.
The marked vertices and claw centres will be called \emph{special}.

\begin{lem}\label{apart}
A path of length $d$ alternating between $X$ and $U$, with $d+5<g_0$,
cannot join distinct special vertices.
\end{lem}
\begin{proof}
At a marked end add its partner in $N$. At a claw centre add the two unused
neighbours in $X$. All additions give new, distinct vertices by girth.
For endpoints in $XX,XU,UU$ the original surpluses are $1,0,-1$ and the
increments are $2,3,4$, respectively. Each contradicts~\eqref{eq:surplus}.
\end{proof}

\subsection{Three neutral switches}\label{switches}

If $\sigma(T)=2$, the switch preserves the size of the cut. For each of the
trees below, any loss from $N$ can be located by following a matching edge
leaving $T$. Indeed, an old edge of $N$ outside $T$ remains in $N$ if both
its ends retain their mates. Thus each lost outside edge can be charged to
a tagged vertex of $T$, with distinct charges for distinct losses since
$N$ is a matching. All local paths drawn in these switches are parts of a
tree. Any unintended coincidence or extra adjacency in the configurations
including the mates would give a cycle of length less than $40$.

\begin{lem}\label{relay}
For $xy\in N$, the number of ends having a contact is at most the number
of tagged ends. In particular, if $x$ is untagged and has a contact, then
$y$ is tagged and has no contact.
\end{lem}
\begin{proof}
Switch $x$ and $y$. Each loses its old mate and becomes matched to its
unique neighbour in $U$. The edge $xy$ stays in $N$, and no other old
edge of $N$ meets $\{x,y\}$. For a contact $xui$, the vertex $i$ keeps
its mate and $ui$ is a new edge of $N$. Contacts at the two ends give
distinct new edges. The loss count above and maximality of $|N|$ prove
the assertion.
\end{proof}

\begin{lem}\label{claw}
Let $u$ be a claw centre with neighbours $x,y,z$, and suppose that $x$ has
a contact $xvi$ with $v\ne u$. Then at least one of $x,y,z$ is tagged.
If $v$ is a double with third neighbour $t$, $i$ is unmarked, and at most
one of $x,y,z,i$ is tagged, then $t$ has no neighbour in $X$.
\end{lem}
\begin{proof}
The three leaves are unmarked by Lemma~\ref{apart}. Switch the claw.
Its surplus is two, $x$ becomes matched to $v$, and $vi$ is a new edge of
$N$. There was no edge of $N$ meeting the claw. Some outside edge must
have been lost, proving the first assertion.

For the second assertion start again with the original cut. Switch the six
vertices $u,x,y,z,v,i$ shown in Figure~\ref{fig:claw}. The surplus is again
two and there is no old edge of $N$ meeting the switched set. The edge
$vt$ becomes a matching edge. The vertex $i$ exchanges its old mate for
its remaining crossing neighbour outside the set, so $vi$ is a new edge
of $N$. If $t$ has a neighbour $r$ in $X$, then $r$ retains its mate and
$tr$ is a second new edge of $N$. At most one loss is possible, a
contradiction.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.28cm,y=.8cm,thick,
  X/.style={circle,draw=ink,fill=ink,inner sep=2.5pt},
  U/.style={circle,draw=ink,fill=white,inner sep=2.5pt}]
\fill[sea!8,rounded corners=9pt] (-.45,-1.86) rectangle (4.38,1.86);
\draw[sea!70!black,dashed,rounded corners=9pt] (-.45,-1.86) rectangle (4.38,1.86);
\draw[ink] (0,1)--(1,0)--(0,-1) (1,0)--(2,0)--(3,0)--(4,1);
\draw[ink] (3,0)--(5,0)--(6.3,0);
\draw[rust,very thick] (0,1)--(-.89,1) (0,-1)--(-.89,-1) (2,0)--(2,-2.07) (4,1)--(5,1.5) (6.3,0)--(7.23,0);
\draw[ink,thin] (0,1)--(.75,2.2) (0,-1)--(.75,-2.2) (4,1)--(4.5,2.25) (5,0)--(5.5,-1);
\draw[sea,ultra thick] (3,0)--(4,1) (5,0)--(6.3,0);
\node[X,label=above:$y$] at (0,1) {};
\node[X,label=below:$z$] at (0,-1) {};
\node[U,label=above:$u$] at (1,0) {};
\node[X,label=above:$x$] at (2,0) {};
\node[U,label=below:$v$] at (3,0) {};
\node[X,label=left:$i$] at (4,1) {};
\node[U,label=above:$t$] at (5,0) {};
\node[X,label=above:$r$] at (6.3,0) {};
\end{tikzpicture}
\caption{The six-vertex switch in Lemma~\ref{claw}. Filled vertices belong
to $X$ before switching, and brown segments are old matching edges. If
$r\in X$ exists, the highlighted edges $vi$ and $tr$ both enter $N$.
The dashed boundary encloses the switched vertices.}\label{fig:claw}
\end{figure}

\section{Local random ranks}\label{ranks}

We want to share a comparison along each component of $M\cup N$ and a
rank along paths alternating between $X$ and $U$. We first cut these two
families of paths into bounded parts. We then reconcile the two prescriptions
at their intersections.

\subsection{Spaced representatives}

\begin{lem}\label{reps}
For any subgraph of $G$ of maximum degree two there is a set of its
vertices at pairwise $G$-distance greater than $q_0$ meeting the interior
of every path of length $3k$ in the subgraph.
\end{lem}
\begin{proof}
Take a maximal collection of vertex-disjoint blocks of $k$ consecutive
vertices along paths. Independently choose one uniform representative of
each block. For each pair of vertices in different blocks at distance at
most $q_0$, forbid choosing both. The event has probability $1/k^2$ and
at most $2k4^{q_0}$ events, including itself, use either block. The
hypothesis of Lemma~\ref{lll} holds by~\eqref{eq:threshold}. This is
the independent transversal argument of Alon~\cite[Proposition~2.4]{Alon}.

On a path indexed from $0$ to $3k$, some block meets the interval from
$k$ to $2k-1$ by maximality. It lies wholly in the interior, since no
branching is possible and a block extends at most $k-1$ steps from a
point of intersection.
\end{proof}

Apply Lemma~\ref{reps} to the graph of $XU$ edges with the special vertices
temporarily removed. It has maximum degree two. Call the representatives
$\mathcal P$. Restore the special vertices and delete every $XU$ edge incident with
$\mathcal P$. Call the components of the remaining $XU$ graph, including isolated
vertices, \emph{atoms}. Any path of length $3k$ in an atom contains a special
vertex, since otherwise it contains an interior representative. A path of
length $6k+1$ would contain two disjoint such intervals and contradict
Lemma~\ref{apart}. Each atom therefore has diameter at most $6k$ and contains
at most one special vertex.

Apply Lemma~\ref{reps} separately to $M\cup N$ to obtain $\mathcal Q$. Call a vertex
\emph{exposed} if it lies within distance six of $\mathcal P\cup\mathcal Q$. Delete each
edge of $N$ with both ends exposed and write $K$ for $M$ together with the
remaining edges of $N$. Every path of length $3k$ in $M\cup N$ contains an
interior representative from $\mathcal Q$ and hence an incident deleted edge of $N$.
By girth the components of $K$ on $X$ are paths of length less than $3k$,
called \emph{pieces}. Each begins and ends with an edge of $M$.

These are all deletions. Both ends of any deleted edge are exposed.
In a block of at most $L$ consecutive vertices of a simple path one sees
vertices within distance six of at most one element of $\mathcal P$ and at most one
of $\mathcal Q$, by their separate spacing. This accounts for at most $2\cdot4^6$
exposed vertices. Partitioning the $n$ departure vertices into such blocks
proves part~1 of Proposition~\ref{walk}.

\subsection{A map of atoms and interpolation on a circle}

For $x\in X$ let $\tau(x)$ be the terminal of its piece reached by entering
$x$ from $\mate x$ and continuing without backtracking. At a terminal
$\tau(x)=x$. A nonterminal is marked, so an atom has at most one
nonterminal. Define a map $\varphi\colon V(G)\to V(G)$ constant on each atom.
If the atom contains a nonterminal $a$, use the value $\tau(a)$.
Otherwise use any fixed vertex of the atom. Each step from $x$ to $\varphi x$
can be realised by an atom path followed, if necessary, by a piece path,
of total length at most $9k$.

\begin{lem}\label{interp}
Put $H=768000$ and $A_*=H/2-1=383999$. Give each vertex $v$ an independent
uniform letter $\xi_v\in\Z/H\Z$. There are ranks
$r(x)\in\{0,\ldots,A_*\}$ with the following properties.
\begin{enumerate}
\item $|r(x)-r(\varphi x)|\le 1$ for every $x$.
\item The rank $r(x)$ uses at most two letters, at fixed vertices $z$
such that $\varphi^i x=\varphi^j z$ for some $0\le i,j\le2H$.
\item Adding the same residue to its input letters, counting coincident
inputs once, gives each possible rank exactly twice as the residue varies.
\end{enumerate}
\end{lem}
\begin{proof}
Choose one root $c$ on each directed cycle of the functional graph of $\varphi$.
For $x$ use the root of the cycle it eventually reaches. Let $d$ be the
first hitting time of $c$ and $t=d\bmod H$. Start with the two vertices
\[
                   a=\varphi^t x,\qquad b=\varphi^{H+t}x .
\]
Replace either by $c$ if it belongs to $\{c,\varphi c,\ldots,\varphi^{2H}c\}$. This
gives the claimed relation between the sources and $x$. Beginning at
$\xi_b$, move clockwise towards $\xi_a$ for $t$ unit steps, stopping if
$\xi_a$ is reached. More explicitly, form
\[
   j=\big(\xi_b+\min\{t,(\xi_a-\xi_b)\bmod H\}\big)\bmod H,\qquad
   r(x)=\min\{j,H-1-j\}.
\]
Translation of the input letters translates $j$, which proves the last
assertion.

If $d>0$, the hitting time at $\varphi x$ is $d-1$. When $t>0$ the two sources
are unchanged and the two positions differ by at most one step. When
$t=0$ the old starting letter becomes the new destination and $H-1$ steps
suffice to reach it. At $x=c$ the replacement rule gives the root letter
at both $c$ and $\varphi c$, since all their provisional sources are among the
first $2H$ iterates of $c$. Finally, folding is $1$-Lipschitz across every
edge of the circle, including the edge from $H-1$ to zero.
\end{proof}

\subsection{Orienting the matching}\label{orientation}

Order the terminals by their ranks, breaking ties by a fixed numbering of
the vertices. Orient a matching edge from $x$ to $\mate x$ precisely when
\begin{equation}\label{eq:compare}
     \ind{\tau(x)\text{ precedes }\tau(\mate x)}=s(x).
\end{equation}
This chooses exactly one direction, since the two terminals are distinct
and $s(x)=s(\mate x)$. Call $x$ a source or a sink according as its matching
edge points out of or into $x$. Define
\[
 b_x=\begin{cases}r(\tau(x))&x\in X,\\r(\varphi x)&x\in U,\end{cases}
 \qquad
 a_x=\begin{cases}
 b_x&x\in X,\ s(x)=1,\ \text{or }x\in U,\ s(x)=0,\\
 A_*-b_x&\text{otherwise}.
 \end{cases}
\]
The following identities are the reason for using the two terminals of a piece.
\begin{lem}\label{relations}
The displayed ranks $a_x$ satisfy the following properties.
\begin{enumerate}
\item On a forward matching step $xy$, $a_x\le a_y$.
\item On an undeleted $XU$ edge $xy$, $|a_x-a_y|\le1$.
\item On an edge of $N\cap K$ the two ends are both sources or both sinks.
For any two consecutive, distinct edges $yx,xp$ of $K$,
\begin{equation}\label{eq:mirror}
                       a_y+a_p=A_*.
\end{equation}
In particular, on $yx\in N\cap K$ with $y$ a sink, $A_*-a_y\le a_x$.
\end{enumerate}
The same statements hold with every matching edge reversed and every
$a_x$ replaced by $A_*-a_x$.
\end{lem}
\begin{proof}
The first assertion follows from~\eqref{eq:compare}. On an atom edge with
$x\in X$ we have $b_x=r(\varphi x)$ if $x$ is a nonterminal, while for a terminal
$b_x=r(x)$ is within one of $r(\varphi x)$ by Lemma~\ref{interp}. The two ends use
the same choice of reflection. This proves the second assertion.

Along a piece the terminals $\tau(x)$ alternate. Crossing a retained edge
of $N$ reverses both the terminal order in the comparison and the cut side,
preserving source status. Over two consecutive edges the terminal is
unchanged and the cut side changes once. This gives~\eqref{eq:mirror}.
For a sink $y$ use the forward step $\mate y\,y$ and
$a_{\mate y}+a_x=A_*$. All arguments persist under the stated reversal,
including the case of ties.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.77cm,y=.75cm,thick,>=stealth]
 \foreach \i/\q/\a in {0/L/b,1/R/d,2/L/{A_*-b},3/R/{A_*-d},4/L/b,5/R/d}{
   \node[fill=ink,inner sep=2.3pt,circle] (x\i) at (\i,0) {};
   \node at (\i,.63) {$\q$};
   \node at (\i,-.65) {$\a$};
 }
 \foreach \i/\j in {0/1,3/2,4/5}
   \draw[->,rust,very thick] (x\i)--node[above,font=\scriptsize]{$M$}(x\j);
 \foreach \i/\j in {1/2,3/4}
   \draw[sea,very thick] (x\i)--node[above,font=\scriptsize]{$N$}(x\j);
\end{tikzpicture}
\caption{A piece with terminals $L,R$ of ranks $b<d$, starting on side
one. The upper labels indicate $\tau$ and the lower labels give $a_x$.
The two matching traversals on either side of an $N$ edge have opposite
signs along the path.}\label{fig:piece}
\end{figure}

\subsection{Which inputs can be averaged?}\label{privacy}

Write $I(x)$ for the set of one or two vertices supplying the letters for
$b_x$. This set is deterministic. A matching comparison depends only on
the letters at the two endpoint sets, even in case of equality. We call
a step $yx$ on a nonbacktracking walk a \emph{test} if
\begin{itemize}
\item $yx\in K$ and it is the last step or the next edge is outside $K$, or
\item $y,x\in U$.
\end{itemize}

\begin{lem}[Separation of inputs]\label{private}
Every vertex of $I(x)$ is at distance at most $R$ from $x$.
If $yx$ is a test on a nonbacktracking walk of length at most $n$, then
$I(y)$ is disjoint from $I(v)$ for every vertex $v$ of the walk from $x$
onwards.
\end{lem}
\begin{proof}
Place two copies, indexed $0,1$, over each vertex and designate one of them.
At $v\in X$ designate the index of $\tau(v)$ in a fixed ordering of the two
terminals of its piece, independent of all random letters. At $v\in U$
designate index $s(v)$. Above a piece edge join equal indices, making two
links. Above any other edge join just the two designated copies. For the
proof at a particular $UU$ test, change that edge alone to two links joining
equal indices.

The designated copies of $v$ and $\tau(v)$ for $v\in X$ are joined along
the piece, by keeping one index throughout. The designated copies of $v$
and $\varphi v$ are joined by at most $9k$ links, first in an atom and then along
a piece. Neither construction uses a $UU$ edge. Thus from the designated
copy of $v$ one can reach the designated copy of each $z\in I(v)$ in at most
\[
                      9k+4H\cdot9k=R
\]
links. First go to the argument of $r$ defining $b_v$, then follow up to
$2H$ steps of $\varphi$ and up to $2H$ such steps in reverse, by
Lemma~\ref{interp}. This proves the radius assertion, hence part~2 of
Proposition~\ref{walk}.

Suppose a letter is used both at $y$ and at a later vertex $v$. Project
the two routes to that letter down to $G$ and take their union with the
walk segment from $y$ to $v$. This connected graph has at most $2R+n$
edges, so it is a tree. Root it at $y$ and assign heights to the two copies
of every vertex. At $y$ use height zero for the designated copy and one for
the other. Across an edge with two links copy both heights along the links.
Across an edge with one link copy the height along it and give the other
copy at the child one more than the copied height. Heights are now constant
along every link, in either direction.

On the test edge the designated indices at $y$ and $x$ are opposite.
Consequently the designated height at $x$ is one. If there is a following
edge, it has only one link, by the test condition and nonbacktracking.
Both heights after that step are at least one, and this persists. The two
routes to the common letter would give its designated copy heights zero
and at least one. This contradiction proves the lemma.
\end{proof}

Thus at a test we may rotate the letters in $I(y)$ together. Every later
observation stays fixed. Averaging over the $H$ rotations makes $a_y$
uniform on $\{0,\ldots,A_*\}$ by Lemma~\ref{interp}. This argument uses
the invariance of the product measure under each rotation. It requires no
independence between different comparisons on the walk.

\section{An induction for sums over walks}\label{induction}

We reduce part~3 of Proposition~\ref{walk} to two local inequalities.
This separates the probabilistic argument from the estimates on a cut.
For an ordered edge $xp$ we will give a \emph{credit} $C(x,p)$, a function
of the letters in $I(x)\cup I(p)$, with
\[
                   1\le C(x,p)\le 4.5\cdot10^{15}.
\]
For a suffix consisting only of $x$ put $C(x,\varnothing)=c_0$.
Given a suffix starting $xp$, let $y$ range over neighbours of $x$ other
than $p$. For the one-vertex suffix take all neighbours. We seek
nonnegative charges $B(p,x,y)$ satisfying
\begin{align}
  \E[\lambda(y,x)C(y,x)Z]&\le \E[B(p,x,y)Z],\label{eq:test}\\
  \sum_y B(p,x,y)&\le C(x,p).\label{eq:row}
\end{align}
Here $Z$ is any nonnegative function of the input letters of the suffix,
and the extended walk has length at most $n$. The second inequality holds
for every assignment of letters. If $p=\varnothing$, we may simply take
$B=\lambda(y,x)C(y,x)$, since $3\cdot3670\cdot4.5\cdot10^{15}<c_0$.

\begin{lem}\label{ind}
Suppose \eqref{eq:test} and \eqref{eq:row} hold for the given orientation
and also with all matching edges reversed and ranks complemented. Then
\eqref{eq:walk} holds.
\end{lem}
\begin{proof}
Fix a suffix $S$ starting at $x$, let $p$ be its next vertex if present,
and let $Z$ be as above. Sum over all $t$-step prefixes $T$ ending at $x$
whose concatenation with $S$ is nonbacktracking, where $t+|S|\le n$. We
claim that
\begin{equation}\label{eq:ind}
            \E\left[Z\sum_T\lambda(T)\right]\le \E[Z C(x,p)].
\end{equation}
For $t=0$ use $C\ge1$. Otherwise group the prefixes by their last edge
$yx$. Apply induction at $y$ with suffix $yxS$ (with the common $x$
written only once) and function $\lambda(y,x)Z$. This is allowed because
the multiplier uses only the inputs at the two ends. We obtain the sum over
$y$ of the left side of~\eqref{eq:test}. Applying~\eqref{eq:test} and then
\eqref{eq:row} proves the claim.

Fix the position $t$ of $z$ on a walk of length $n$. For each suffix $S$
from $z$ use~\eqref{eq:ind} with $Z=\lambda(S)$ and $C(z,p)\le c_0$.
It remains to bound $\E\sum_S\lambda(S)$. Reverse each suffix and reverse
the orientation of $M$. The product stays the same, and~\eqref{eq:ind}
in the reversed system with one-vertex suffix $z$ gives a bound of $c_0$.
Thus the contribution is at most $c_0^2$ per position. Sum over the $n+1$
positions. In particular no independence of the two halves was used.
\end{proof}

\subsection{What the credits have to measure}

For a first approximation, follow a walk backwards over one matching edge
and then over two undeleted crossing edges through $U$. The two crossings
cost a factor at most $40^{-2}$. The forward matching step contributes
$3670$, but forces its starting rank to be at most the ending rank.
Averaging its starting rank therefore applies a partial sum to the cost
of the preceding branches. This explains the two main features of the
construction below. Each vertex in $X$ has a function of its rank, called
its price, and its update depends on the partial sum of prices two crossing
steps away from its mate. A retained edge of $N$ needs a separate term
because successive steps in $K$ share the same two terminal inputs. We will
charge such a pair without trying to average inside it.

\section{Prices on the branches of the cut}\label{branches}

Divide the $384000$ ranks into $1200$ bins of width $320$, numbered from
zero. For vectors on these bins write
\[
  (Sf)(i)=\sum_{j=0}^i f(j),\qquad S^0f=f,\qquad J_r=S^r\one .
\]
Inequalities between vectors are coordinatewise. We identify a constant
with the corresponding constant vector. We will use the integer unit
$\unit=10^6$ to shorten large numbers.

\subsection{Small trees in one branch}

For a directed crossing edge $pu$ consider a tree of crossing edges
rooted at $u$, avoiding $p$, to which we may attach $p$ by $pu$.
Call the branch $pu$ \emph{live at budget $j$} if such a tree on at most
$j$ vertices has surplus at least one. Call it \emph{strong} if a tree on
at most seven vertices has surplus at least two. The root is counted,
the parent is excluded. We use only trees of size at most $15$. When two
such trees are attached to a common parent in different branches, they are
disjoint and the union with the parent is induced, by girth. The same
holds for the successive attachments below, all involving fewer than $40$
vertices.

Here are the local implications of~\eqref{eq:surplus}.
\begin{enumerate}
\item At a vertex $x\in X$ at most one crossing branch is live at budget
$15$. Two gains and $x$ itself would give surplus at least three.
\item A child in $X$ gives an immediate gain of one. If its parent is in $U$
and the child is marked, adding its partner in $N$ gives a gain of two
in that child's branch. A vertex of $U$ with two children live at budget
seven gives a live branch at budget $15$, since its own cost is one.
\item If $x\in X$ has a neighbour $u\in U$ with children $y,z$ other than
$x$ and $uy$ is strong, then $xu$ is live at budget $15$ and $uz$ cannot
be live at budget seven. Indeed a further gain through $z$ would give
surplus at least $1-1+2+1=3$ including $x,u$.
\end{enumerate}

For a directed $UU$ edge $pu$ assign a constant $W(p,u)$ by the first
applicable row below. Here a child of $u$ means a neighbour other than $p$.
\begin{equation}\label{eq:W}
\begin{array}{c@{\qquad}l}
  e=2\,900\,000 & u\text{ has no child in }X,\\
  w=27\unit & pu\text{ is not live at budget seven},\\
  v=51\unit & pu\text{ is not strong},\\
  u_*=58\unit & \text{otherwise}.
\end{array}
\end{equation}
The small first value is possible because $2u_*=40e$. This will pay for
both continuations when a walk stays in $U$.

For arbitrary nonnegative integer vectors $P_x$ at $x\in X$ put
\begin{equation}\label{eq:hub}
\begin{aligned}
 I_{u,y}&=\begin{cases}P_y&y\in X,\\ W(u,y)&y\in U,\end{cases}
  &&(u\in U,\ y\sim u),\\
 H_{p,u}&=\sum_{y\sim u,\ y\ne p} I_{u,y}
  &&(u\in U,\ p\sim u),\\
 F_x^{\,P}&=\sum_{u\sim x,\ u\in U} H_{x,u} &&(x\in X).
\end{aligned}
\end{equation}
We abbreviate $F_x^{\,P}$ to $F_x$ when the prices are understood.
Thus $F_x$ adds exactly those two-step branches from $x$ whose intermediate
vertex belongs to $U$. In particular a marked vertex has just one summand.

\subsection{Bounds at a fixed order of summation}

Fix an order $r$ and an index $i$. To make the role of the local
configuration explicit we work with four numbers $a,b,c,j$, where
$j=J_r(i)$ and $c\le a\le b$. Assume
\begin{equation}\label{eq:cover}
 (S^rP_y)(i)\le
 \begin{cases}
   a &\text{if }y\in X\text{ is unmarked},\\
   c &\text{if }y\in X\text{ is unmarked and tagged},\\
   b &\text{if }y\in X\text{ has a contact}.
 \end{cases}
\end{equation}
All applicable inequalities are imposed simultaneously. We first bound
one summand of $F_x$.

\begin{lem}\label{branchbounds}
For $x\in X$ and $u\in U$ adjacent, the following are upper bounds for
$(S^rH_{x,u})(i)$. In the third column assume in addition that $xu$ is
not live at budget $15$.
\[
\begin{array}{lll}
\toprule
 u & \text{general bound}& \text{additional bound}\\
\midrule
 \text{claw centre}&2a&\text{impossible}\\
 \text{double with a marked child}&b+wj&\text{impossible}\\
 \text{double with an unmarked child}&a+vj&a+wj\\
 \text{single}&2vj&(v+w)j\\
\bottomrule
\end{array}
\]
Each unmarked tagged child may be charged $c$ in place of $a$.
\end{lem}
\begin{proof}
A claw has two unmarked children by Lemma~\ref{apart}, and these make
the branch live. For a double, the child in $X$ has a contact through
$u$. If marked, it gives a gain of two with its partner in $N$, making
$xu$ live. The other child cannot be live at budget seven by the third
observation above, so costs at most $w$. If the child in $X$ is unmarked,
the other child cannot be strong because the first is live. It costs at
most $v$. When $xu$ is not live at budget $15$, the other child cannot
even be live at budget seven.

A single has two children in $U$. If either branch is strong the other is
not live at budget seven, so the total is at most $(u_*+w)j\le 2vj$.
Otherwise both cost at most $v$. If $xu$ is not live at budget $15$,
neither child branch is strong and at most one is live at budget seven.
All conclusions follow by linearity of $S^r$.
\end{proof}

Define $D_0(a,b,c,j)$ to be the maximum of the seven expressions in the
right column of Table~\ref{tab:profiles} and put
\begin{equation}\label{eq:dplus}
 D_+(a,b,c,j)=\max\{D_0(a,b,c,j),\ 3a+ej,\ 2a+c+wj\}.
\end{equation}
\begin{table}[ht]
\centering\small
\begin{tabular}{@{}ll@{}}
\toprule
Two neighbours in $U$ of an unmarked, untagged $x$ & Bound on $(S^rF_x)(i)$\\
\midrule
Two doubles with unmarked children, or a claw and a single & $2a+(v+w)j$\\
Two doubles with one marked child & $a+b+2wj$\\
Claw and double, exactly one tagged child & $2a+c+ej$\\
Single and double with a marked child & $b+(v+2w)j$\\
Single and double with an unmarked child & $a+(2v+w)j$\\
Two singles & $(3v+w)j$\\
Claw and double, at least two tagged children & $a+2c+wj$\\
\bottomrule
\end{tabular}
\caption{The seven bounds defining $D_0$. Children in this table exclude
$x$. A claw stands for its centre.}\label{tab:profiles}
\end{table}

\begin{lem}\label{profiles}
Under~\eqref{eq:cover} one has
\[
 (S^rF_x)(i)\le
 \begin{cases}
 D_0(a,b,c,j)&x\text{ unmarked and untagged},\\
 D_+(a,b,c,j)&x\text{ unmarked and tagged},\\
 a+wj&x\text{ marked with a contact},\\
 (v+w)j&x\text{ marked without a contact}.
 \end{cases}
\]
\end{lem}
\begin{proof}
If $x$ is marked then the branch to its partner in $N$ is live. The
remaining branch has the additional bound in Lemma~\ref{branchbounds},
and a contact distinguishes a double from a single.

If $x$ is unmarked it has two neighbours in $U$, at most one giving a
live branch at budget $15$. Use the additional bound on at least one of
them. For two doubles with unmarked children this gives
$(a+vj)+(a+wj)$. With a marked child its double is live, so we get
$(b+wj)+(a+wj)$. For a single and a double with a marked child the
bound is $(v+w)j+b+wj$. With an unmarked child either choice of the
nonlive branch gives at most $a+(2v+w)j$. For two singles we obtain
$2vj+(v+w)j$. A claw is live, so its companion is a single or a double
with an unmarked child. The single gives the first row of the table.

It remains to consider a claw and a double. Write the three other
$X$-vertices as $y,z,i'$ in the roles of $y,z,i$ in Lemma~\ref{claw}.
They are all unmarked. The remaining branch through the double costs
at most $w$. If at most one of $x,y,z,i'$ is tagged, the second part of
Lemma~\ref{claw} reduces this cost to $e$. If $x$ is untagged, at least
one of $y,z$ is tagged by the first part of that lemma. This gives
$2a+c+ej$ with just one tag and at most $a+2c+wj$ with more.
If $x$ is tagged, no additional tag gives $3a+ej$, and at least one gives
at most $2a+c+wj$. These are exactly the extra terms in~\eqref{eq:dplus}.
\end{proof}

The order of taking a maximum and a sum matters in Lemma~\ref{profiles}.
For instance the maximum of the totals of $(2,2)$ and $(1,4)$ is five,
whereas the total of their coordinatewise maximum is six. At a fixed
vertex, its children and their tags are the same in every term of the
iterated sum. Thus the third row of Table~\ref{tab:profiles} uses exactly
two bounds $a$, one bound $c$ and the constant $ej$ \emph{after} applying
$S^r$. This observation will let us work with just four iterations of $S$
and one final summation.

\section{A system of prices for the whole graph}\label{prices}

We now specify the numerical inequalities and use them to produce one
choice of $P$ valid simultaneously at all vertices. The vectors in this
section have $1200$ entries indexed as before. Use the abbreviations
\[
  i^+=\min(i+1,1199),\qquad i^\dagger=\min(1200-i,1199).
\]
The second expression includes one bin of allowance for reflection and
rounding. Define the nondecreasing vector
\begin{equation}\label{eq:tax}
 (\tax f)(i)=\max_{0\le h\le i}
       \left\lceil\frac{3670(h+1)f(h^\dagger)}{1200}\right\rceil .
\end{equation}
Its form comes from paying $3670$ on at most a fraction $(i+1)/1200$
of the rotations, with a price evaluated at a reflected rank.

\subsection{A finite numerical lemma}\label{numeric}

We use vectors $\alpha_r,\beta_r,\gamma_r$ for $0\le r\le 5$ and
$\rho_r$ for $r=0,1$. They will bound the prices of unmarked vertices,
vertices with a contact, unmarked tagged vertices, and all vertices of $X$,
respectively. In terms of their order-zero values define
\begin{equation}\label{eq:lh}
\begin{aligned}
 \Lo&=\max\{\alpha_0+w,\ v+w\},\\
 \Hi&=\max\{2\alpha_0,\ \beta_0+u_*,\ 2u_*\},\\
 \Up&=\max\{\Lo+\Hi,\ \Lo+250\unit\}.
\end{aligned}
\end{equation}
Thus $\Lo$ bounds a branch that is not live at budget $15$ and $\Hi$
bounds any branch from $X$ through $U$. The following five vectors will
be used in the price update.
\begin{equation}\label{eq:res}
\begin{aligned}
 \oa(i)&=40\Hi(i^+),\\
 \nb&=10^{10}+\tax(\Lo+250\unit),&
 \nf&=10^{10}+\tax(\Up),\\
 \ed&=\tax(79\unit),&
 \et&=\tax(\Lo+\unit).
\end{aligned}
\end{equation}
For $0\le r\le4$ and vectors $Y,Z$ put
\begin{equation}\label{eq:cost}
 \cost_r(Y,Z)=
 \left\lceil\frac{146800Y+1200\big(S^r Z+(31\cdot10^9+64000)J_r\big)}
 {76\,800\,000}\right\rceil .
\end{equation}
Here $Y$ is already a bound at order $r+1$, whereas $Z$ is given at
order zero. To write the inequalities compactly put
\[
\begin{aligned}
 D_r^{\,0}&=D_0(\alpha_{r+1},\beta_{r+1},\gamma_{r+1},J_{r+1}),&
 D_r^{\,+}&=D_+(\alpha_{r+1},\beta_{r+1},\gamma_{r+1},J_{r+1}),\\
 Y_r^-&=(v+w)J_{r+1},&
 Y_r^+&=\alpha_{r+1}+wJ_{r+1}.
\end{aligned}
\]

\begin{lem}[Integer inequalities]\label{num}
There are nonnegative nondecreasing integer vectors as above with
$(\alpha_5,\beta_5,\gamma_5)=(S\alpha_4,S\beta_4,S\gamma_4)$ satisfying,
for $0\le r\le4$,
\begin{equation}\label{eq:mainnum}
\begin{aligned}
 \gamma_r&\ge\max\{\cost_r(Y_r^-,\oa+\et),\ \cost_r(Y_r^+,\oa+\ed)\},\\
 \alpha_r&\ge\max\{\gamma_r,\ \cost_r(D_r^{\,0},\oa)\},\\
 \beta_r&\ge\max\{\alpha_r,\ \cost_r(D_r^{\,+},\nb),\
                  \cost_r(\max\{Y_r^-,Y_r^+\},\nf+\et)\},\\
 \rho_r&\ge\max\{\beta_r,\ \cost_r(D_r^{\,+},\nf)\}\qquad(r=0,1).
\end{aligned}
\end{equation}
They also satisfy
\begin{equation}\label{eq:limits}
\begin{gathered}
 \rho_0\le9\cdot10^9,\qquad \Lo+\unit\le10^{10},\qquad \Up\le3\cdot10^{10},\\
 \oa\le\nb\le\nf\le120\cdot10^{12},\qquad
 \max\{\ed,\et\}\le120\cdot10^{12}.
\end{gathered}
\end{equation}
At index $1199$, suppressing the argument, we have
\begin{equation}\label{eq:av}
\begin{aligned}
 \alpha_1+\beta_1+2\cdot10^{10}&\le48000u_*,\\
 \alpha_1+1200u_*+10^{10}&\le48000w,\\
 2\alpha_1+2\cdot10^{10}&\le48000v,\\
 \rho_1+1200u_*+10^{10}&\le48000v .
\end{aligned}
\end{equation}
\end{lem}
\begin{proof}
Use the integer iteration of Appendix~\ref{app:num}. The appendix gives
the entire finite calculation, including the checks at the last index.
\end{proof}

\subsection{From the numerical lemma to vertex prices}

Let $R_x$ be a reserve for arrival at $x$ along a crossing edge and let
$E_x$ account for a crossing just before arrival along a matching edge.
Their exact roles will be verified in \secref{charge}. Choose
\begin{equation}\label{eq:choice}
\begin{aligned}
 R_x&=\begin{cases}
 \oa& x\text{ unmarked},\\
 \nb& x\text{ marked, untagged and having a contact},\\
 \nf& \text{otherwise},
 \end{cases}\\[2pt]
 E_x&=\begin{cases}
 0& x\text{ untagged},\\
 \ed& x\text{ tagged and unmarked, with a contact at }\mate x,\\
 \et& \text{otherwise}.
 \end{cases}
\end{aligned}
\end{equation}
Define the following map on nonnegative integer prices for $X$ by
\begin{equation}\label{eq:update}
 (TP)_x=1+\left\lfloor
 \frac{146800\,S F_{\mate x}^{\,P}
             +1200(R_x+E_x+31\cdot10^9)}
 {76\,800\,000}\right\rfloor .
\end{equation}

\begin{lem}\label{fixed}
There are positive nondecreasing integer prices $P_x$ with $TP=P$
such that, for $0\le r\le4$,
\begin{equation}\label{eq:valid}
 \begin{aligned}
 S^rP_x&\le\alpha_r &&\text{if }x\text{ is unmarked},\\
 S^rP_x&\le\gamma_r &&\text{if }x\text{ is unmarked and tagged},\\
 S^rP_x&\le\beta_r &&\text{if }x\text{ has a contact},\\
 S^rP_x&\le\rho_r &&\text{for all }x\in X\text{ when }r\le1.
 \end{aligned}
\end{equation}
\end{lem}
\begin{proof}
Suppose $P$ satisfies~\eqref{eq:valid}. Its first three bounds hold also
at order five, by summing at order four. Apply $S^r$ to~\eqref{eq:update},
bounding the floor from above by its argument. Since
$76\,800\,000=1200\cdot64000$, the added one contributes $64000J_r$
inside the parentheses of~\eqref{eq:cost}. We obtain
\[
           S^r(TP)_x\le \cost_r(S^{r+1} F_{\mate x}^{\,P},R_x+E_x).
\]
Use Lemma~\ref{profiles} at $\mate x$ with order $r+1$.
If $x$ is unmarked and tagged, its mate is marked and the first argument
is bounded by $Y_r^-$ or $Y_r^+$ according as $\mate x$ has no contact
or has one. The second argument is respectively $\oa+\et$ or $\oa+\ed$.
This gives the first line of~\eqref{eq:mainnum}. If $x$ is unmarked
and untagged, its mate is also unmarked and untagged, giving
$\cost_r(D_r^{\,0},\oa)$.

If $x$ is marked and untagged, its mate is unmarked and tagged, so
$D_r^{\,+}$ applies. A contact at $x$ gives reserve $\nb$ and hence
the bound $\beta_r$. Without a contact we need only $\rho_r$ at the
first two orders, for which $\nf$ is allowed. Finally, if $x$ is marked
and tagged, its mate is marked, giving first argument at most
$\max\{Y_r^-,Y_r^+\}$ and second argument $\nf+\et$. These are all the
cases. The inclusions $\gamma_r\le\alpha_r\le\beta_r$ and
$\beta_r\le\rho_r$ when $r\le1$ give~\eqref{eq:valid} for $TP$.

Start with zero prices and iterate $T$. The map is monotone, so the
sequence is nondecreasing in the iteration number. It is bounded by
$\rho_0$ on a finite set of integer coordinates and therefore stabilises.
Equation~\eqref{eq:update} gives positivity and monotonicity in the bin
index, since the partial sum and the two added vectors are nondecreasing.
\end{proof}

Fix these prices. A useful form of~\eqref{eq:update} is
\begin{equation}\label{eq:ask}
 64000P_x-R_x\ \ge\
       \frac{146800}{1200} S F_{\mate x} + E_x +31\cdot10^9 .
\end{equation}
All $H_{p,u}$ and $F_x$ are nondecreasing and positive. In particular
$H_{p,u}\le18\cdot10^9$ by~\eqref{eq:limits}. Lemmas~\ref{branchbounds}
and~\ref{profiles} at order zero also give, for $x\in X$,
\begin{equation}\label{eq:bounds}
\begin{aligned}
 H_{x,u}&\le\Hi &&(u\sim x,\ u\in U),\\
 F_x&\le\Lo+\Hi\le\Up,\\
 F_x&\le\low_x:=
 \begin{cases}\Lo& x\text{ has a contact},\\78\unit&\text{otherwise}\end{cases}
 &&(x\text{ marked}).
\end{aligned}
\end{equation}
Indeed, at least one of the two crossing branches at $x$ is not live
at budget $15$. It goes through $U$ and costs at most $\Lo$.
The other contributes at most $\Hi$ to $F_x$.

\subsection{Averaging at two consecutive unmatched vertices}

\begin{lem}\label{uu}
For $p,u\in U$ adjacent, either $H_{p,u}$ is constant and at most
$40W(p,u)$, or
\begin{equation}\label{eq:hubavg}
      (SH_{p,u})(1199)+10^{10}\le48000\, W(p,u).
\end{equation}
\end{lem}
\begin{proof}
If both children lie in $U$, use $2u_*=40e$. Suppose there is one child
$y\in X$. The other contributes at most $1200u_*$ to the sum. If $pu$
is not live at budget seven, $y$ is unmarked, since a marked child gives
a gain with its $N$ partner. Use $\alpha_1$ and the second inequality
of~\eqref{eq:av}. Otherwise $W(p,u)\ge v$, and $\rho_1$ and the last
inequality suffice.

If both children lie in $X$, both have a contact and at most one is
marked by Lemma~\ref{apart}. The branch is live. A marked child would
make it strong by including its $N$ partner and the other child. Thus for
a branch that is not strong we may use $2\alpha_1$, and for a strong one
we may use $\alpha_1+\beta_1$. Apply the third and first inequalities of
\eqref{eq:av}, respectively.
\end{proof}

\section{Paying for a backward extension}\label{charge}

It remains to prove~\eqref{eq:test} and~\eqref{eq:row}. Throughout the
section we may work with either direction system of Lemma~\ref{relations}.
For $h=0,1,2$ put
\[
 i_h(x)=\min\left(1199,\left\lfloor\frac{a_x+h}{320}\right\rfloor\right),
 \qquad i(x)=i_0(x).
\]
The two shifts allow a walk to cross two atom edges. We will use
\begin{equation}\label{eq:binfacts}
 i_2(x)\le i(x)^+,\qquad
 a_y+a_p=A_*\ \Longrightarrow\ i_2(y)\le i(p)^\dagger .
\end{equation}
The second inequality follows by substituting $a_y=383999-a_p$.

\subsection{Credits and charges}

For a marked vertex $y$ put
\[
  \prior_y=\begin{cases}
    \Lo+250\unit&y\text{ tagged},\\
    \Up&y\text{ untagged}.
  \end{cases}
\]
For $yx\in M$ define
\begin{equation}\label{eq:extra}
 \extra_{yx}(i)=
 \begin{cases}
 0 & y\text{ unmarked},\\
 79\unit & y\text{ marked with a contact and }x\text{ unmarked},\\
 \Lo(i^\dagger)+\unit &\text{otherwise}.
 \end{cases}
\end{equation}
The smaller middle term is where we use the absence of a contact at the
other end of an edge of $N$ in Lemma~\ref{relay}.

We give the credits for $yx$ in three groups. The scales $64000=40^3$,
$1600=40^2$ and $40$ absorb consecutive crossings of factor at most $1/40$.
For $yx\notin K$ put
\begin{equation}\label{eq:co}
 C(y,x)=\begin{cases}
 64000P_y(i(y)) & y\in X,\\
 1600H_{x,y}(i_1(y))& y\in U .
 \end{cases}
\end{equation}
For $yx\in M$ put
\begin{equation}\label{eq:cm}
 C(y,x)=40F_y(i_2(y))+
 \begin{cases}
 \extra_{yx}(i(x))&y\text{ a source},\\
 120\cdot10^{12}&y\text{ a sink}.
 \end{cases}
\end{equation}
For $yx\in N\cap K$ put
\begin{equation}\label{eq:cn}
 C(y,x)=\begin{cases}
 40\big(\low_y(i_2(y))+\unit\big)&y\text{ a source},\\
 40\cdot10^{10}+3670\cdot40\,\prior_y(i(x)^\dagger)&y\text{ a sink}.
 \end{cases}
\end{equation}
In the last line the large term covers the possibility of a forward
matching traversal just before $yx$. It depends on $i(x)$ because the
vertex two steps before $x$ has the complementary rank.

All these credits depend only on the two endpoint inputs. By
\eqref{eq:limits} and~\eqref{eq:bounds},
\begin{equation}\label{eq:sizeC}
 1\le C(y,x)\le 4.5\cdot10^{15},
 \qquad C(y,x)\le122\cdot10^{12}\quad(yx\in M).
\end{equation}
In fact the largest possible expression in~\eqref{eq:cn} is bounded by
$40\cdot10^{10}+3670\cdot40\cdot3\cdot10^{10}$.
For a backward matching step we thus have
\begin{equation}\label{eq:back}
            \lambda(y,x)C(y,x)
            \le (200\,000/D)\,122\cdot10^{12}\le25\unit .
\end{equation}

For $y,x,p$ consecutive on the walk choose $B(p,x,y)$ according to
Table~\ref{tab:charges}. All entries are nonnegative by~\eqref{eq:ask}.
Recall that for a one-vertex suffix the charges have already been handled
in \secref{induction}.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}ll@{}}
\toprule
Condition & $B(p,x,y)$\\
\midrule
$yx,xp\in K$ & $\lambda(y,x) C(y,x)$\\
$yx\in M,\ xp\notin K$ & $64000P_x(i(x))-R_x(i(x))$\\
$yx\in N\cap K,\ xp\notin K$ & $R_x(i(x))$\\
$yx\in N\setminus K$ & $200\,000$\\
$y\in U,\ x\in X$ & $40H_{x,y}(i_2(x))$\\
$y\in X,\ x\in U$ & $1600P_y(i_1(x))$\\
$y,x\in U$ & $1600W(x,y)$\\
\bottomrule
\end{tabular}
\caption{Charges for prepending $yx$ to a suffix starting $xp$.
Consecutive piece edges are charged at actual cost.}\label{tab:charges}
\end{table}

\subsection{Verification of the sum of charges}\label{rows}

We first prove~\eqref{eq:row} pointwise. If $x\in U$ the two charges
sum to $1600H_{p,x}(i_1(x))$ by~\eqref{eq:hub}, exactly $C(x,p)$.
Suppose henceforth that $x\in X$.

\paragraph{The next edge $xp$ is outside $K$.}
One possible predecessor is $\mate x$ and its charge is
$64000P_x(i)-R_x(i)$, where $i=i(x)$. The other predecessor costs at
most $R_x(i)$. For a retained edge of $N$ this is the specified charge.
For a deleted edge of $N$ use $200\,000\le40\Hi(i^+)$. For a predecessor
in $U$ use $40H_{x,y}(i_2(x))\le40\Hi(i^+)$.
In both cases $40\Hi(i^+)=\oa(i)\le R_x(i)$ by~\eqref{eq:limits}.
This proves the required sum bound.

\paragraph{The next edge $xp$ belongs to $M$.}
The predecessors in $U$ together cost $40F_x(i_2(x))$. If $x$ is unmarked
this is all. Otherwise write $y$ for its partner in $N$. A deleted edge
costs $200\,000$, covered by either of the nonzero terms
in~\eqref{eq:cm} following $40F_x$. For a retained edge and $x$ a sink,
\eqref{eq:sizeC} gives $\lambda(y,x)C(y,x)\le4.5\cdot10^{15}/40
\le120\cdot10^{12}$.

Suppose $yx$ is retained and $x$ a source. Then $y$ is also a source.
By~\eqref{eq:cn} and~\eqref{eq:binfacts} the charge is at most
\[
       \low_y(i_2(y))+\unit\ \le\ \Lo(i(p)^\dagger)+\unit .
\]
When the middle line of~\eqref{eq:extra} applies to $xp$, $x$ is untagged
and has a contact. Lemma~\ref{relay} says that $y$ has no contact. The
left side is then $78\unit+\unit=79\unit$, justifying that line as well.

\paragraph{The next edge $xp$ belongs to $N\cap K$.}
One predecessor is in $U$ and costs $40F_x(i_2(x))\le40\low_x(i_2(x))$.
The other is $y=\mate x$. If $x$ is a source, $yx$ is backward and
\eqref{eq:back} is absorbed by the $40\unit$ in~\eqref{eq:cn}. If $x$ is a
sink, $yx$ is forward. Put $j=i(p)^\dagger$. Then $i_2(y)\le j$ by
\eqref{eq:mirror} and~\eqref{eq:binfacts}. If $y$ is unmarked, then
$\extra_{yx}=0$ and $C(y,x)\le40\Up(j)$. If $y$ is marked, use
$F_y\le\Lo$ and $\extra_{yx}\le10^{10}=40\cdot250\unit$.
In either case $C(y,x)\le40\prior_x(j)$, since $x$ is tagged precisely
when $y$ is marked. Multiplying by $3670$ and adding the charge from $U$
gives at most the sink line of~\eqref{eq:cn}. This completes the proof
of~\eqref{eq:row}.

\subsection{Verification of the expectation inequality}\label{expect}

We now prove~\eqref{eq:test}. For two consecutive edges of $K$ the charge
is the actual cost. On a deleted edge of $N$ we have
$\lambda C\le4.5\cdot10^{15}/D<200\,000$. For an undeleted $XU$ edge,
the ranks differ by at most one. Hence $i(y)\le i_1(x)$ and
$i_1(y)\le i_2(x)$. Multiplying~\eqref{eq:co} by at most $1/40$ and using
monotonicity gives the two $XU$ charges in Table~\ref{tab:charges}.
On a deleted $XU$ edge the same inequalities on costs follow from the
coarse bounds
\[
  64000\cdot9\cdot10^9/D<1600,\qquad
  1600\cdot18\cdot10^9/D<40
\]
and positivity of the integer prices and branch sums.

In the three remaining cases $yx$ is a test. Fix the letters and average
over simultaneous rotations of the letters in $I(y)$. By Lemma~\ref{private}
the suffix function $Z$ is unchanged, as are all the charges in these
three cases. A bound for the rotation average of $\lambda(y,x)C(y,x)$
by the specified charge therefore implies~\eqref{eq:test} upon taking
expectations. Write $\langle\,\cdot\,\rangle$ for the rotation average.

For $i=i(x)$ the number of rotations with $a_y<320(i+1)$ is $640(i+1)$.
For every nonnegative vector $f$ and $0\le h\le2$,
\begin{equation}\label{eq:pad}
 \left\langle\ind{a_y<320(i+1)}\, f(i_h(y))\right\rangle
 \ \le\ \frac{640(Sf)(i)+4f(i^+)}{768000}.
\end{equation}
Indeed, every rank occurs twice. Translate the initial interval of ranks
by $h$ places. Drop the loss at the start and add at most $2h$ copies of
the next bin at the end, clipping at $1199$. This proves~\eqref{eq:pad}
even at the last bin.

\paragraph{A matching edge $yx$ followed by $xp\notin K$.}
On a forward traversal, $a_y\le a_x<320(i+1)$. The extra term of
\eqref{eq:cm} depends only on $i$ and the cut. In view of
\eqref{eq:tax}, \eqref{eq:res}, \eqref{eq:choice} and~\eqref{eq:extra},
\begin{equation}\label{eq:bonus}
      \frac{3670(i+1)}{1200}\extra_{yx}(i)\le E_x(i).
\end{equation}
Indeed, a marked $y$ makes $x$ tagged. If in addition $x$ is unmarked
and $y$ has a contact, the selected vector is $\ed$ and the extra term
is $79\unit$. In the other marked case $\et$ applies. For an unmarked $y$
the term vanishes. Using~\eqref{eq:pad} with $f=F_y$, $h=2$, and using
\eqref{eq:back} for the backward traversal, we get
\begin{align*}
 \langle\lambda(y,x)C(y,x)\rangle
 &\le \frac{146800}{1200}(SF_y)(i)
       +\frac{4\cdot146800}{768000}F_y(i^+)+ E_x(i)+25\unit\\
 &\le \frac{146800}{1200}(SF_y)(i)+E_x(i)+31\cdot10^9\\
 &\le 64000P_x(i)-R_x(i).
\end{align*}
Here $146800=3670\cdot40$, $F_y(i^+)\le3\cdot10^{10}$, and the final
line is~\eqref{eq:ask} since $y=\mate x$. This calculation explains the
partial sum in the price update.

\paragraph{An edge $yx\in N\cap K$ followed by $xp\notin K$.}
If $y$ is a source then $\lambda C\le\Lo(i_2(y))+\unit\le10^{10}$.
For a sink there is the further cost $3670\prior_y(i^\dagger)$ in the
upper bound from~\eqref{eq:cn}. By Lemma~\ref{relations} a sink satisfies
$A_*-a_y\le a_x$, which occurs for at most $640(i+1)$ rotations. Hence
\[
   \langle\lambda(y,x)C(y,x)\rangle
       \le 10^{10}+\frac{3670(i+1)}{1200}\prior_y(i^\dagger).
\]
If $x$ is untagged and has a contact, Lemma~\ref{relay} makes $y$ tagged,
so $\prior_y=\Lo+250\unit$ and $\nb(i)$ covers this expression. Otherwise
$\prior_y\le\Up$ and $\nf(i)$ suffices. In either case the bound is
$R_x(i)$. This is the second use of the two-vertex switch.

\paragraph{A step $yx$ with both vertices in $U$.}
Put $f=H_{x,y}$. We need
$\langle f(i_1(y))\rangle\le40W(x,y)$ by~\eqref{eq:co}. This holds
directly in the constant case of Lemma~\ref{uu}. Otherwise use
\eqref{eq:pad} at $1199$ and~\eqref{eq:hubavg}. The result follows from
\[
  \frac{640(48000W(x,y)-10^{10})+4\cdot18\cdot10^9}{768000}
            \ \le\ 40 W(x,y).
\]
This completes~\eqref{eq:test}.

\begin{proof}[Conclusion of the proof of Proposition~\ref{walk}]
The representatives give the bound on deleted crossings, and
Lemma~\ref{private} gives the radius of dependence. The preceding
verification of~\eqref{eq:row} and~\eqref{eq:test} used only properties of
the ranks and orientations that persist under reversal. Lemma~\ref{ind}
therefore proves~\eqref{eq:walk}. This proves the proposition and completes
the proof of Theorem~\ref{main}.
\end{proof}

\section{Further questions}\label{outlook}

The natural target remains $K_{5/2}$. There is a specific change of regime
in the present argument. On the doubled colour scale for a general ratio
$p/q$, a forward step gains $2q$ and each crossing costs $p-2q$. A forward
step followed by three crossings thus has weight $8q-3p$. For $258/89$
this is $-62$, whereas for $5/2$ it is $1$. In particular, even a walk
in which every two successive forward steps are separated by three
crossings can have positive weight at the pentagon target. The rank
agreement used here controls gaps of two. It would be useful to find a
choice of cut and ranks that also controls the three-crossing gaps.

There is a separate endpoint question in~\eqref{eq:interval}. Hatami's
construction rules out $K_{7/3}$ itself at arbitrarily large girth.
To obtain $r^*>7/3$ by this route one would have to exhibit, for some
fixed $p/q>7/3$, cubic graphs of arbitrarily large girth with no
homomorphism to $K_{p/q}$.

\appendix
\section{Reproducing the integer inequalities}\label{app:num}

Here are full instructions for constructing the witness in
Lemma~\ref{num}. They use only nonnegative integers. Write
$(\mathcal Mf)(i)=\max_{0\le j\le i}f(j)$ for the running maximum.
Keep five rows, of orders zero to four, for each of $\alpha,\beta,\gamma$.
Initially all are zero. Complete each family by taking its order-five row
to be the partial sum of its fourth row. Compute $J_0,\ldots,J_5$ once.

One round uses the \emph{old} rows to form~\eqref{eq:lh},
\eqref{eq:res} and all $D_r^{\,0},D_r^{\,+},Y_r^-,Y_r^+$ from
Table~\ref{tab:profiles} and~\eqref{eq:dplus}. For each $0\le r\le4$
compute in the following order, where the primes on the right refer to
rows just obtained in this round.
\begin{align*}
 \gamma'_r&=\mathcal M\max\{\cost_r(Y_r^-,\oa+\et),
                    \cost_r(Y_r^+,\oa+\ed)\},\\
 \alpha'_r&=\mathcal M\max\{\gamma'_r,\cost_r(D_r^{\,0},\oa)\},\\
 \beta'_r&=\mathcal M\max\{\alpha'_r,\cost_r(D_r^{\,+},\nb),
              \cost_r(\max\{Y_r^-,Y_r^+\},\nf+\et)\},\\
 \rho'_r&=\mathcal M\max\{\beta'_r,\cost_r(D_r^{\,+},\nf)\}\qquad(r=0,1).
\end{align*}
Replace all rows simultaneously and recompute the order-five rows as
above. After $149$ rounds one further round leaves the rows unchanged.
Thus the inequalities~\eqref{eq:mainnum} follow by comparing the two
successive arrays. Equivalently, one can just check the inequalities on
the given rows. This latter method is used in Lean. No convergence
assertion about an infinite iteration is involved.

For clarity, the following are exact final entries.
\[
\begin{array}{lrr}
\toprule
  &\text{order zero at }1199&\text{order one at }1199\\
\midrule
 \alpha &5\,513\,739\,825&1\,178\,984\,262\,464\\
 \beta  &6\,793\,241\,256&1\,464\,840\,172\,995\\
 \gamma &2\,327\,417\,251&519\,264\,686\,402\\
 \rho   &6\,834\,083\,097&1\,511\,461\,537\,439\\
\bottomrule
\end{array}
\]
The right sides minus the left sides in~\eqref{eq:av}, in order, are
\[
 120\,175\,564\,541,\quad 37\,415\,737\,536,\quad
 70\,031\,475\,072,\quad 856\,938\,462\,561 .
\]
For~\eqref{eq:limits} check each of the $1200$ indices, using
\eqref{eq:lh}--\eqref{eq:res}. The accompanying \code{check\_tables.py}
performs these comparisons, all $6000$ index and order checks in
\eqref{eq:mainnum}, and the three power comparisons~\eqref{eq:ratecheck}.
It reads the integer rows directly from \code{Numeric.lean} and uses only
the Python standard library. The separate scripts \code{solver.py} and
\code{gen.py} generate the witness using arbitrary-precision integers.
None of these scripts is needed to check the Lean proof.

\section{The formal theorem}\label{app:lean}

The declaration \code{Cubic.Final.highGirthCubic} in \code{Lean/Final.lean}
is the formal version of Theorem~\ref{main}. The girth threshold is quantified
before the vertex type and the adjacency relation, so it is uniform in the
order of the graph. A finite list covers the vertex type. The relation is
irreflexive and symmetric, and every vertex has exactly three distinct
neighbours. The girth hypothesis bounds the length of every simple cycle
from below. The conclusion gives a map into \code{Fin 258} satisfying both
modular inequalities of Theorem~\ref{main} on every ordered edge. The completion
argument for Corollary~\ref{subc} is separate from the formal theorem.

Table~\ref{tab:lean} relates the proof to the source files. Lean clears
denominators in the averages and uses the integer multipliers $D\lambda$.
For the branch estimates it proves that the required trees can be attached
to a previously constructed tree within the size budget of \secref{branches}.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}ll@{}}
\toprule
Part of the proof & Selected Lean modules\\
\midrule
\sr{reduction}, potentials and avoidance &
 \code{Colouring}, \code{Cycles}, \code{LocalLemma}, \code{Avoid}, \code{Final}\\
\sr{struct}, maximum cut and switches &
 \code{Cut}, \code{Special}, \code{Switch}, \code{Boundary}, \code{Bare}, \code{Marks}\\
\sr{ranks}, decomposition and ranks &
 \code{Packing}, \code{Atoms}, \code{Assembly}, \code{Phases}, \code{Layout}\\
\sr{privacy}, separation and rotation &
 \code{Private}, \code{PathScore}, \code{Spin}, \code{Ordering}, \code{Model}\\
\sr{induction}, sums over walks &
 \code{Sweep}, \code{Induction}, \code{Fork}\\
\sr{branches}, bounds on branches &
 \code{Surplus}, \code{Double}, \code{Center}, \code{Branch}, \code{Fan}, \code{Pool}\\
\sr{prices}, prices and arithmetic &
 \code{Moments}, \code{Numeric}, \code{Data}, \code{Invariant}, \code{Fixed}\\
\sr{charge}, local inequalities &
 \code{Estimates}, \code{Rates}, \code{Joint}, \code{Row}, \code{Mtest}, \code{Other}\\
\bottomrule
\end{tabular}
\caption{A guide to the formalisation. Module names omit the
\code{.lean} extension.}\label{tab:lean}
\end{table}

\section{Verification of the Lean certificate}\label{app:verify}

To check the proof, unpack the archive and open a shell in the directory
containing \code{check.sh}. Use Lean 4.19.0, as specified by
\code{lean-toolchain}. The standard Lean distribution suffices. Run
\begin{center}
\begin{tabular}{@{}l@{}}
\code{lean -{}-version}\\
\code{bash check.sh}
\end{tabular}
\end{center}
The script copies the 60 Lean source files into a fresh temporary directory
and compiles them in dependency order, treating warnings as errors. It
rejects proof placeholders and additional axiom declarations. The build
requires neither Mathlib nor the Python programs used to find the tables.

In particular, the Lean kernel checks the integer inequalities of
Lemma~\ref{num} directly. The declaration \code{Cubic.Smooth.Flow.numbers}
covers all $1200$ bins in blocks of $20$, including the recurrences for
the auxiliary sums. The declaration \code{Cubic.Smooth.Flow.caps} checks
the four endpoint inequalities in~\eqref{eq:av}. Thus the proof uses the
entries of the tables without assuming that the search converges.

The final module prints the statement of \code{Cubic.Final.highGirthCubic}
and its axiom dependencies. The script checks that these are exactly
\code{propext}, \code{Classical.choice} and \code{Quot.sound}, and that
\code{Cubic.Smooth.Flow.numbers} uses only \code{propext} and \code{Quot.sound}.
A successful run ends with the message
\begin{center}
\code{The full theorem and the numerical certificate passed the axiom audit.}
\end{center}
The archive includes the full output of a successful run in
\code{verification.txt}.

\medskip
\noindent The necessary files are available at \url{https://doi.org/10.5281/zenodo.25909248}.


\addcontentsline{toc}{section}{References}
\begin{thebibliography}{99}
\small
\setlength{\itemsep}{2pt plus .2pt minus .5pt}

\bibitem{Alon}
N. Alon,
The linear arboricity of graphs,
\emph{Israel J. Math.} \textbf{62} (1988), 311--325.
\doi{10.1007/BF02783300}.

\bibitem{Brooks}
R. L. Brooks,
On colouring the nodes of a network,
\emph{Proc. Cambridge Philos. Soc.} \textbf{37} (1941), 194--197.
\doi{10.1017/S030500410002168X}.

\bibitem{CG}
E. Csóka and B. Gerencsér,
Independent sets of density greater than $22/49$ in subcubic graphs of
large girth, preprint (2026).
\href{https://arxiv.org/abs/2612.50097}{arXiv:2612.50097}.

\bibitem{DS}
M. DeVos and R. Šámal,
High-girth cubic graphs are homomorphic to the Clebsch graph,
\emph{J. Graph Theory} \textbf{66} (2011), 241--259.
\doi{10.1002/jgt.20580}.

\bibitem{EL}
P. Erdős and L. Lovász,
Problems and results on 3-chromatic hypergraphs and some related questions,
in \emph{Infinite and Finite Sets} (Keszthely, 1973),
Colloq. Math. Soc. János Bolyai \textbf{10}, North-Holland, Amsterdam,
1975, 609--627.

\bibitem{FP}
A. Frieze and W. Pegden,
Between 2- and 3-colorability,
\emph{Electron. J. Combin.} \textbf{22} (2015), P1.34.
\doi{10.37236/4673}.

\bibitem{GTZ}
L. A. Goddyn, M. Tarsi and C.-Q. Zhang,
\href{https://www.math.wvu.edu/~cqzhang/Publication-files/my-paper/JGT-1998-Frac-Flow.pdf}{On $(k,d)$-colorings and fractional nowhere-zero flows},
\emph{J. Graph Theory} \textbf{28} (1998), 155--161.

\bibitem{Haj}
H. Hajiabolhassan,
On colorings of graph powers,
\emph{Discrete Math.} \textbf{309} (2009), 4299--4305.
\doi{10.1016/j.disc.2009.01.004}.

\bibitem{Hatami}
H. Hatami,
\href{https://www.sciencedirect.com/science/article/pii/S0095895604001212}{Random
cubic graphs are not homomorphic to the cycle of size 7},
\emph{J. Combin. Theory Ser. B} \textbf{93} (2005), 319--325.
\doi{10.1016/j.jctb.2004.11.004}.

\bibitem{HZ}
H. Hatami and X. Zhu,
The fractional chromatic number of graphs of maximum degree at most three,
\emph{SIAM J. Discrete Math.} \textbf{23} (2009), 1762--1775.
\doi{10.1137/080712635}.

\bibitem{KKV}
F. Kardoš, D. Král' and J. Volec,
Fractional colorings of cubic graphs with large girth,
\emph{SIAM J. Discrete Math.} \textbf{25} (2011), 1454--1476.
\doi{10.1137/100812082}.

\bibitem{KNS}
A. V. Kostochka, J. Nešetřil and P. Smolíková,
Colorings and homomorphisms of degenerate and bounded degree graphs,
\emph{Discrete Math.} \textbf{233} (2001), 257--276.
\doi{10.1016/S0012-365X(00)00245-4}.

\bibitem{Nes99}
J. Nešetřil,
Aspects of structural combinatorics (Graph homomorphisms and their use),
\emph{Taiwanese J. Math.} \textbf{3} (1999), 381--423.
\doi{10.11650/twjm/1500407157}.

\bibitem{Nes13}
J. Nešetřil,
A combinatorial classic --- sparse graphs with high chromatic number,
in \emph{Erdős Centennial}, Bolyai Soc. Math. Stud. \textbf{25},
Springer, 2013, 383--407.
\doi{10.1007/978-3-642-39286-3_15}.

\bibitem{NO}
J. Nešetřil and P. Ossona de Mendez,
A note on circular chromatic number of graphs with large girth and similar problems,
\emph{J. Graph Theory} \textbf{80} (2015), 268--276.
\doi{10.1002/jgt.21849}.

\bibitem{SGZ}
C. Schmidt, N.-E. Guenther and L. Zdeborová,
Circular coloring of random graphs: statistical physics investigation,
\emph{J. Stat. Mech. Theory Exp.} (2016), 083303.
\doi{10.1088/1742-5468/2016/08/083303}.

\bibitem{Vince}
A. Vince,
Star chromatic number,
\emph{J. Graph Theory} \textbf{12} (1988), 551--559.
\doi{10.1002/jgt.3190120411}.

\bibitem{WW}
I. M. Wanless and N. C. Wormald,
Regular graphs with no homomorphisms onto cycles,
\emph{J. Combin. Theory Ser. B} \textbf{82} (2001), 155--160.
\doi{10.1006/jctb.2000.2014}.

\bibitem{Zhu02}
X. Zhu,
Circular colouring and orientation of graphs,
\emph{J. Combin. Theory Ser. B} \textbf{86} (2002), 109--113.
\doi{10.1006/jctb.2002.2117}.

\bibitem{Zhu}
X. Zhu,
Recent developments in circular colouring of graphs,
in \emph{Topics in Discrete Mathematics}, Algorithms Combin. \textbf{26},
Springer, 2006, 497--550.
\doi{10.1007/3-540-33700-8_25}.
\end{thebibliography}
\end{document}